\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={A counterexample to dimension drop for consistent flows on Galton--Watson trees}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\UNIF}{\mathsf{UNIF}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dimH}{\dim_{\mathrm H}}
\title{A counterexample to dimension drop for\\consistent flows on Galton--Watson trees}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We construct a consistent flow rule on unmarked Galton--Watson trees
that differs almost surely from the limit uniform flow and has full
Hausdorff dimension with positive probability. The offspring law has
mean two, no leaves and finite $\E[K\log K]$. The flow splits at
vertices with successively larger numbers of children. Between splits,
a unique maximizer of a score determined by offspring counts directs
the flow. This gives a negative answer to the dimension question of
Lyons, Pemantle and Peres.
\end{abstract}

\section{The question and the construction}

Let $T$ be a locally finite rooted tree without leaves, with root $o$.
Write $|x|$ for the depth of $x$, $K(x)$ for its number of children,
$T(x)$ for its descendant tree and $Z_n(T)$ for the size of generation $n$.
On the boundary $\partial T$ of infinite rays, the distance between
distinct rays is $e^{-r}$ if their last common vertex has depth $r$.
A unit flow assigns mass one to $o$ and divides the mass of each vertex
among its children in nonnegative amounts. These masses are the cylinder
probabilities of a boundary measure. Its Hausdorff dimension is the
infimum of the Hausdorff dimensions of its full-measure Borel sets.
Unsubscripted logarithms are natural.

A consistent flow rule is a Borel, rooted-isomorphism-equivariant
assignment $T\mapsto\Theta_T$ of unit flows such that whenever a child
$x$ of $o$ has $\Theta_T(x)>0$,
\[
 \Theta_T(y)/\Theta_T(x)=\Theta_{T(x)}(y)\qquad(y\in T(x)).
\]
See \cite[\S\S4--5]{LPP} and \cite[\S17.5]{LP}.
For a Galton--Watson law $\PP$ of mean $m$, write $\UNIF_T$ for the
limit uniform flow \cite[(6.2)]{LPP}, \cite[(17.7)]{LP}. Its mass at $x$
is the limiting fraction of generation $n$ descended from $x$.
We verify existence and positivity directly for our example.

\begin{theorem}\label{thm:main}
There is a nonconstant positive integer offspring variable $K$ with
$\E K=2$ and $\E[K\log K]<\infty$, and a consistent flow rule $\Theta$,
such that for the corresponding Galton--Watson tree
\[
 \Theta_T\ne\UNIF_T\quad\text{almost surely},\qquad
 \dimH(\Theta_T)=\log 2\quad\text{on a set of positive probability}.
\]
\end{theorem}

This disproves the conjecture in the first sentence of
\cite[\S10, Question~1]{LPP}, restated in \cite[Question~3.2]{Open}
and \cite[Conjecture~17.23]{LP}. In the note following Question~3.2,
Lyons, Pemantle and Peres report that V.~Kaimanovich also made this
conjecture in a personal communication at Cornell in April 1993.
The dimension-drop theorem of
\cite[Theorem~7.1]{LPP} gives the almost sure strict inequality
when a finite stationary measure equivalent to the tree law exists.

Here is the idea. A vertex with $2^{j^2}$ children can split its mass
among at least $2^{j^2-4j}$ of them and still impose a rare condition on
each chosen child. We require that this child lead to a vertex with
$2^{(j+1)^2}$ children at a prescribed distance, where the construction
can continue. The distance between splits is $j^2+j+2$, so even if
the flow makes no other choices, the loss per unit distance tends to
zero. The main issue is to recognize the route at every intermediate
vertex using only its own descendant tree.

\section{A unique destination}

For integers $j\ge0$ put $N_j=2^{j^2}$ and $a_j=2^{-j^2-j}$. Take
\[
 p_{N_j}=a_j\ (j\ge3),\qquad
 p_1=\sum_{j\ge3}(N_j-2)a_j,\qquad
 p_2=1-\sum_{j\ge3}(N_j-1)a_j
\]
and set all other probabilities to zero. Since $\sum_{j\ge3}N_ja_j=1/4$,
both $p_1$ and $p_2$ are positive. The probabilities sum to one and
the mean is two. The contribution of the $N_j$ with $j\ge3$ to
$\E[K\log K]$ is
$(\log 2)\sum_{j\ge3}j^2 2^{-j}<\infty$.
Under $\PP$ all vertices reproduce independently with this law.

For every positive child count set $w(k)=\lfloor\log_2 k\rfloor$,
so in particular $w(2)=1$ and $w(N_j)=j^2$ for every $j\ge0$.
Define
\[
 S(T)=\sup_{v\in T}\bigl(w(K(v))-|v|\bigr),\qquad
 F(s)=\PP(S(T)<s).
\]
Call $v$ the maximizer if $S(T)$ is finite and $v$ is the unique
vertex attaining it. On moving the root down the path to $v$, the
scores of all remaining vertices increase by the same amount. Hence
$v$ remains the maximizer in each of these descendant trees.

For integers $s\ge0$ the event $S<s$ is exactly the condition
$K(v)<2^{s+|v|}$ at every vertex $v$, since all scores are integers.
Under the specified offspring law, for $s\ge2$ the event $S\ge s$
requires a vertex with
$N_l$ children at depth at most $l^2-s$ for some $l\ge3$ with $l^2\ge s$.
This holds even for an infinite supremum since the scores are integers.
The expected number of such vertices at depth $r$ for fixed $l$
is $2^r a_l$, by independence of reproduction at that level. Thus
\begin{equation}\label{eq:tail}
 1-F(s)\le
 \sum_{\substack{l\ge3\\l^2\ge s}}a_l\sum_{r=0}^{l^2-s}2^r
 \le 2^{1-s}\sum_{\substack{l\ge3\\l^2\ge s}}2^{-l}.
\end{equation}
Write $K=K(o)$ and for $j\ge0$ let $A_j$ consist of the trees with
$K=N_j$ and maximizer $o$. Every child subtree has its scores reduced
by one when viewed from $o$. Hence the second condition, given the
first, is that every child subtree have $S<j^2+1$. For $j\ge3$
the union bound therefore gives
\begin{equation}\label{eq:root}
 \PP(A_j^c\mid K=N_j)\le N_j(1-F(j^2+1))\le 2^{-j}.
\end{equation}

For $j\ge0$ put $d_j=(j+1)^2-j$. For a Borel set $B\subseteq A_{j+1}$, let
$H_j(B)$ consist of trees with a maximizer $v$ at depth $d_j$ such that
$T(v)\in B$. Such trees have $S=j$.

\begin{lemma}\label{lem:path}
For every sufficiently large $j$ and every such $B$,
\[
 \PP(H_j(B))\ge 2^{d_j-1}\PP(B).
\]
\end{lemma}
\begin{proof}
For $0\le r\le d_j$ consider the same event with depth $r$ in place of
$d_j$. At $r=0$ it is exactly $B$. At depth $r\ge1$ the required maximum
score is $h=(j+1)^2-r$. The root must have $w(K)<h$. Exactly one child
subtree must satisfy the event for $r-1$, with maximum $h+1$, and all
other child subtrees must have score strictly below $h+1$. These
conditions are necessary and sufficient. Conditional on $K$, the
choices of the distinguished child are disjoint events and the child
subtrees are independent. Consequently increasing $r$ by one multiplies
the preceding probability by
\[
 M(h)=\E\bigl[K\ind_{\{w(K)<h\}}F(h+1)^{K-1}\bigr],
 \qquad
 \PP(H_j(B))=\PP(B)\prod_{h=j}^{(j+1)^2-1}M(h).
\]
For $h\ge j$, restrict the expectation to $K\le 2^{j/2}$. Then
$w(K)<h$ and, by \eqref{eq:tail},
$F(h+1)^{K-1}\ge1-(K-1)2^{-h}\ge1-2^{-j/2}$. Hence
\[
 M(h)\ge
 \left(2-\sum_{\substack{l\ge3\\l^2>j/2}}2^{-l}\right)(1-2^{-j/2})
 \ge 2(1-\varepsilon_j),\qquad
 \varepsilon_j=2^{-\lfloor\sqrt{j/2}\rfloor}+2^{-j/2}.
\]
Since $d_j\varepsilon_j\to0$, the product is at least
$2^{d_j}(1-d_j\varepsilon_j)\ge2^{d_j-1}$ for all sufficiently large $j$.
\end{proof}

\section{Splits that can continue indefinitely}

Choose $J\ge5$ so that Lemma~\ref{lem:path} applies for all $j\ge J$.
This cutoff is used only in estimates. Set $b_j=2^{\max\{j^2-4j,0\}}$
and define, simultaneously for all $j\ge0$,
\begin{align*}
 G_{j,0}&=A_j,\\
 G_{j,n+1}&=A_j\cap
 \bigl\{T:\#\{x:|x|=1,\ T(x)\in H_j(G_{j+1,n})\}\ge b_j\bigr\},\\
 G_j&=\bigcap_{n\ge0}G_{j,n},\qquad
 \operatorname{Aim}_j=H_j(G_{j+1}).
\end{align*}
All these events are Borel. For example, using finite words to index
vertices, the condition that a specified vertex uniquely maximizes the
score is a countable intersection of comparisons of integer scores.
Subtree tests at a specified vertex are Borel, and the existence of a
vertex satisfying such tests is a countable union. The descriptions
are invariant under all reorderings of siblings.

Monotonicity of $H_j$ gives $G_{j,n+1}\subseteq G_{j,n}$ by induction.
In a given child subtree the maximizer, when it exists, is unique
independently of $n$. Thus $H_j(G_{j+1})=\bigcap_n H_j(G_{j+1,n})$.
The qualifying children form decreasing finite sets, so
\begin{equation}\label{eq:continue}
 T\in G_j\quad\Longrightarrow\quad
 \#\{x:|x|=1,\ T(x)\in\operatorname{Aim}_j\}\ge b_j.
\end{equation}

\begin{lemma}\label{lem:good}
For every $j\ge J$, $\PP(G_j)\ge a_j/2$.
\end{lemma}
\begin{proof}
We prove $\PP(G_{j,n}\mid K=N_j)\ge1/2$ for every $j\ge J$
by induction on $n$. The base case follows from \eqref{eq:root}.
Assume the bound at $n$ for all indices. Lemma~\ref{lem:path} gives
\[
 q:=\PP(H_j(G_{j+1,n}))\ge 2^{d_j-1}a_{j+1}/2=2^{-2j-3}.
\]
Condition only on $K=N_j$. The number $X$ of qualifying children in
the definition of $G_{j,n+1}$ has binomial law with mean
$u=N_jq\ge2^{j^2-2j-3}$ and variance at most $u$.
Since $b_j\le u/2$, Chebyshev's inequality gives
$\PP(X<b_j\mid K=N_j)\le4/u$. The root condition may depend on $X$,
but the union bound and \eqref{eq:root} give
\[
 \PP(G_{j,n+1}^c\mid K=N_j)
 \le 2^{-j}+4\cdot 2^{-j^2+2j+3}<1/2.
\]
This closes the induction. Continuity from above proves the result.
\end{proof}

\section{The rule and its dimension}

At the root of any tree use the following probabilities.
\begin{enumerate}
\item If $T\in G_j$ for some $j\ge0$, split equally among all
children $x$ with $T(x)\in\operatorname{Aim}_j$. Give zero to the others.
\item If there is an integer $s\ge0$ with $K<2^s$ for which exactly
one child $x$ satisfies $S(T(x))\ge s+1$, send all mass to $x$.
\item In every other case split equally among all children.
\end{enumerate}
The first case determines $j$ uniquely from $K$, and
\eqref{eq:continue} ensures a nonempty set of recipients. In this case
$K<2^s$ forces $s>j^2$, whereas every child subtree has $S<j^2+1$.
Thus case 2 is impossible. In case 2 the sets of children meeting
the score threshold decrease as $s$ increases, so all thresholds
giving a singleton select the same child. The chosen subtree may
itself have tied highest scores or unbounded scores. These tests
therefore specify the rule on every tree, even with child counts
outside the offspring support.

Multiplying these probabilities along
paths, using the rule on the descendant tree at each step, defines
$\Theta_T$. The Borel tests above and finite products give Borel
cylinder masses, since the threshold test uses a countable union
over $s$. The rule commutes with rooted isomorphisms, conserves
mass and is consistent by cancellation of the initial path product.
For clarity, one can choose an ordered representation of an unordered
tree in a Borel way. At each depth take the first ordered version of
the finite truncation, in a fixed enumeration, extending the previously
chosen one. Such an extension exists by transporting the earlier order
through an isomorphism of the shorter truncations. The resulting
ordered tree represents the given tree since isomorphisms of all
finite truncations admit a compatible sequence by finite branching.
Equivariance makes the assignment independent of the chosen order.

If trees with finite side branches are included in the space of
infinite trees, one can first retain just the vertices on infinite rays
and assign zero elsewhere. This operation is Borel since a vertex is
retained precisely when it has descendants at every distance. It
commutes with passage to a retained descendant tree.

For $T\in G_j$, every child receiving mass has a maximizer at distance
$d_j$ in its own subtree. On the path from that child to the maximizer,
the destination remains the unique maximizer by Section~2.
Before reaching it, let $s$ be its current score. The current root
has height strictly below $s$, and the child on the path has subtree
score $s+1$. Every other child subtree has score strictly below $s+1$.
Hence case 2 applies with this $s$ and sends all mass towards the
destination. After exactly $1+d_j$ edges from the initial root the
descendant tree belongs to $G_{j+1}$.

Fix $T\in G_J$ and for $N\ge J$ let
\[
 D_N=\sum_{j=J}^{N-1}(1+d_j),\qquad
 L_N=\sum_{j=J}^{N-1}(j^2-4j).
\]
At depth $D_N$ every vertex of positive mass has descendant tree in
$G_N$ and mass at most $2^{-L_N}$, by induction using
\eqref{eq:continue}. For $D_N\le r<D_{N+1}$, every depth-$r$ cylinder
still has mass at most $2^{-L_N}$. Since $1+d_j=j^2+j+2$,
$L_N/D_{N+1}\to1$. For any $0<s<\log 2$ all cylinders of sufficiently
large depth $r$ therefore have mass at most $e^{-sr}$.

Singletons have zero mass, and every boundary subset of positive
diameter has diameter $e^{-r}$ for some integer $r$ and lies in a
single depth-$r$ cylinder. Thus every sufficiently fine countable
cover of a full-measure Borel set has sum of $s$-powers of diameters
at least one. This proves $\dimH(\Theta_T)\ge\log 2$ throughout $G_J$.
Conversely, for $t>\log 2$,
$\E\sum_{r\ge0}Z_r e^{-tr}=\sum_{r\ge0}2^r e^{-tr}<\infty$.
The level covers therefore give $\dimH(\partial T)\le t$ almost surely.
Taking a sequence $t\downarrow\log 2$ and applying
Lemma~\ref{lem:good} proves the dimension assertion of
Theorem~\ref{thm:main}.

\section{Distinction from the limit uniform flow}

For completeness we show directly that $\UNIF_T$ gives all vertices
positive mass almost surely. Write $W_n=2^{-n}Z_n$. Its increment is
\[
 W_{n+1}-W_n=2^{-n-1}\sum_{|v|=n}(K(v)-2).
\]
Write $K=U_n+V_n$ with $U_n=K\ind_{\{K\le 2^{n/2}\}}$.
Use the corresponding centered variables at each vertex in the sum.
Given the tree through generation $n$, reproduction there is independent,
and $\operatorname{Var}(U_n)\le 2^{n/2}\E K$. By Cauchy--Schwarz for
the centered $U_n$ sum and the triangle inequality for the centered
$V_n$ sum,
\[
 \E|W_{n+1}-W_n|
 \le 2^{-n-1}\sqrt{2^n\,2^{n/2}\E K}+\E V_n.
\]
The first term is summable and
$\sum_{n\ge0}\E V_n\le \E[K(1+2\log K/\log 2)]<\infty$.
Hence $W_n$ converges almost surely and in $L^1$ to a nonnegative
$W$ of mean one. The branching identity
$W(T)=\tfrac12\sum_{|x|=1} W(T(x))$ yields $z=\E z^K$ for
$z=\PP(W=0)$. Since $z<1$, $K\ge1$ and $p_2>0$, we have $z=0$.
The same convergence and positivity hold simultaneously in all
descendant trees, by conditioning at each level. Taking the limit of
the generation fractions gives
\[
 \UNIF_T(x)=\lim_{n\to\infty}\frac{Z_{n-|x|}(T(x))}{Z_n(T)}
 =\frac{W(T(x))}{2^{|x|}W(T)}>0.
\]

Now let $E$ be the event that the root has two children, one child
subtree lies in $A_3$ and the other has $S<9$. This event has
positive probability by independence, \eqref{eq:tail} and
\eqref{eq:root}. The subtree in $A_3$ has score $9$, and $2<2^8$.
Case 2 with $s=8$ assigns zero mass to the other child.

Almost surely some descendant tree belongs to $E$. Indeed, $Z_r$ is
nondecreasing and tends to infinity almost surely. Otherwise it would
eventually stay at a fixed positive integer $k$, whereas given $Z_r=k$
the probability of staying there for the next $l$ generations is
$p_1^{kl}\to0$. The probability of no occurrence at level $r$ is
$\E[(1-\PP(E))^{Z_r}]\to0$. At any occurrence the excluded child
has zero mass under $\Theta_T$, regardless of the mass entering its
parent. This proves the almost sure distinction and completes the
proof of Theorem~\ref{thm:main}.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proof and wrote the manuscript.
There has been no independent human verification.

\end{document}